\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{xcolor}
\usepackage{enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Integral Hodge classes on products}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={First Failures of the Integral Hodge Conjecture on Products of Simple Abelian Varieties},
  pdfkeywords={Integral Hodge conjecture, abelian varieties, Jacobians, products, algebraic cycles}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\CH}{\mathrm{CH}}
\allowdisplaybreaks[2]
\begin{document}
\title{First Failures of the Integral Hodge Conjecture\\
on Products of Simple Abelian Varieties}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
How many factors are needed to detect a failure of the integral Hodge
conjecture for cycles of dimension $d$? For smooth projective complex
varieties with torsion-free homology, an elementary support argument
gives an upper bound of $2d$. We attain this bound with mutually
isogenous simple abelian varieties. On each set of $2d$ distinct
factors we can prescribe the entire obstruction group independently
as any finite abelian group. All smaller cycle dimensions have zero
obstruction on every product of powers. We also compute the first
nonzero groups on the powers of a single simple abelian variety.
As an application, a variety and its dual can have independently
prescribed first failure dimensions greater than one, while their
product already fails for curves. The proof uses the exact order of
a curve obstruction on a hyperelliptic Jacobian quotient. Congruences
between pairings compute the integral Hodge lattice, and specialization
detects the coefficients of algebraic cycles.
\end{abstract}



\section{Where can an obstruction first occur?}

For a smooth projective complex variety $X$ with torsion-free
integral homology let
\[
 D_{[q]}(X)=
 \frac{H_{2q}(X,\ZZ)\cap H_{2q}(X,\mathbb C)^{-q,-q}}
 {\operatorname{cl}(\mathrm{CH}_q(X))}.
\]
The index $q$ is the dimension of the cycles. This convention keeps
the index fixed as factors are added. We ask whether the first
nonzero group can require the presence of many different factors.

\begin{proposition}\label{prop:bound}
Let $X=\prod_{t\in T}X_t$ be a finite product of connected smooth
projective complex varieties with torsion-free integral homology.
For $I\subseteq T$ let $X_I=\prod_{t\in I}X_t$ and put
\[
 D_{[d]}^\circ(X_I)=
 \bigcap_{t\in I}\ker\bigl(D_{[d]}(X_I)
 \xrightarrow{(\operatorname{pr}_{I\setminus\{t\}})_*}
 D_{[d]}(X_{I\setminus\{t\}})\bigr).
\]
For $d\ge1$ the inclusions obtained by fixing base points give
\[
 D_{[d]}(X)\simeq
 \bigoplus_{\substack{I\subseteq T\\|I|\le2d}}D_{[d]}^\circ(X_I).
\]
In particular, vanishing on all subproducts of at most $2d$ factors
implies vanishing on $X$. This last assertion also holds for
disconnected factors.
\end{proposition}
\begin{proof}
Let $P_t$ replace coordinate $t$ by its base point. The induced
commuting idempotents preserve integral Hodge classes and algebraic
classes. Expand $\prod_{t\in T}(P_t+(1-P_t))$. The term with $1-P_t$
exactly on $I$ selects the integral K\"unneth summands with positive
degrees precisely on $I$, so it vanishes if $|I|>2d$. Its image on
the quotient is the indicated reduced group. Indeed projection onto
$X_I$ and reinsertion of the base points are inverse on these images,
and a deletion has the same kernel as deletion followed by reinsertion.
For disconnected factors, apply vanishing separately to the products
of connected components, using additivity over disjoint unions.
\end{proof}

\begin{theorem}\label{thm:product}
Let $d,l\ge1$. Give a finite abelian group $M_I$ for every
$2d$-element subset $I$ of $\{1,\ldots,l\}$. There are mutually
isogenous simple complex abelian varieties $Y_1,\ldots,Y_l$ such that
for $X=\prod_iY_i^{k_i}$ with $k_i\ge0$ of positive sum,
\[
 D_{[u]}(X)=0\quad(0\le u<d),\qquad
 D_{[d]}(X)\simeq\bigoplus_{|I|=2d}M_I^{\oplus\prod_{i\in I} k_i}.
\]
Each copy occurs in homological degree one on each of the selected
positions and degree zero elsewhere. All rational Hodge classes on
these products are generated by divisors. When $l=2d$ and $M_I\ne0$,
the common endomorphism ring can be the full ring of integers of
a totally real field of degree equal to the minimum number of
generators of $M_I$.
\end{theorem}

For example, take $d=2$ and four labels. We can arrange that every
proper subproduct satisfies the conjecture for surfaces on all its
powers, while the product of all four has obstruction
$\ZZ/8\ZZ\oplus\ZZ/72\ZZ$ for surfaces. Curves have no obstruction
even on powers of the full product.

\begin{theorem}\label{thm:power}
Let $d\ge1$, let $M$ be a finite abelian group, and let $r\ge1$
be at least its minimum number of generators. There is a simple
complex abelian variety $Y$ with endomorphism ring the full ring of
integers of a totally real field of degree $r$ such that for $k\ge1$
\[
 D_{[u]}(Y^k)=0\quad(0\le u<d),\qquad
 D_{[d]}(Y^k)\simeq M^{\oplus\binom{k+2d-1}{2d}}.
\]
All rational Hodge classes on all powers are generated by divisors.
\end{theorem}

For $M\ne0$, Theorem~\ref{thm:power} fixes both the first dimension
of failure and its multiplicity on every power. For $M=0$ the
assertion is vanishing through dimension $d$.

\subsection{Relation to earlier work}

For one-cycles on principally polarized abelian varieties the minimal
class controls integral algebraicity \cite{BG,V}. The case $d=1$ of
Theorem~\ref{thm:power} is already known with a principal polarization
\cite[Theorem 1.1]{Li}. The simultaneous construction of
\cite[Theorem 5.1]{Li} uses local lengths satisfying, in particular,
$b_{ij}\le\min(b_{ii},b_{jj})$ and $b_{ij}+b_{jk}\le b_{jj}+b_{ik}$.
These are hypotheses of that construction. Here we allow general
isogeny quotients and obtain arbitrary symmetric arrays in dimension one.
In particular both diagonal groups can be zero while the mixed
group is nonzero. The latter behavior is excluded for principally
polarized factors by the product statement following
\cite[Theorem 1.1]{BG}. We impose no principal polarization.

For a very general principally polarized abelian variety of dimension
$g\ge4$, Engel, de Gaay Fortman and Schreieder
\cite[Theorem 1.1]{EGS} prove an evenness obstruction in every
codimension $2\le c\le g-1$. In particular it is already present
for curves. For a prime divisibility statement in that setting
see \cite[Theorem 1.1, version 1]{ES}. We do not use that statement.
Our varieties lie in special families. The problem here
is to retain integral algebraicity in every smaller cycle dimension
and to compute the full cokernel in the first exceptional dimension.

A related lattice calculation occurs for products of elliptic curves.
Rudd \cite[Propositions 2.1, 7.5 and 7.11]{R} studies multilinear
components. In the examples of \cite[Corollary 7.9]{R}, the quotient
by products of lower-degree integral Hodge classes can be cyclic of
arbitrarily large prime-power order even though every integral Hodge
class is algebraic. A projected abelian subvariety supplies a generator.
In our setting the decisive step is to
compute the image of \emph{all} algebraic cycles after the lattice
calculation.

\subsection{One formula for all products}

We use a separate symmetric matrix for each place over finitely
many rational primes. The entries may be chosen independently on
and above the diagonal.

\begin{theorem}\label{thm:pair}
Fix positive integers $d,r,l$ and a finite set $S$ of primes
containing $2$. For each $p\in S$ prescribe $r$ symmetric $l$ by
$l$ matrices $(b_{ij,v})$ of nonnegative integers. There is a
totally real field $H$ of degree $r$ in which every $p\in S$ splits
completely. Index the $r$ matrices at $p$ by its places $v\mid p$.
There are mutually isogenous simple complex abelian varieties $Y_i$
with endomorphism ring $O=\mathcal O_H$ having the following properties.

For any nonempty product $X$ of copies of the $Y_i$, let $T$ be
the set of positions and $i(t)$ the label of the copy in position
$t$. For each multiset $D$ of $2d$ elements of $T$, written
$t_1,\ldots,t_{2d}$, put
\[
 b_v(D)=\min_{1\le a<b\le 2d} b_{i(t_a)i(t_b),v}.
\]
Then $D_{[u]}(X)=0$ for $0\le u<d$ and
\begin{equation}\label{eq:answer}
 D_{[d]}(X)\simeq
 \bigoplus_D\ \bigoplus_{p\in S}\ \bigoplus_{v\mid p}
           \ZZ/p^{b_v(D)}\ZZ .
\end{equation}
Here an exponent zero contributes the trivial group. The multiplicity
of each position in $D$ gives its homological degree. All rational Hodge
classes on every such product are generated by divisors.
\end{theorem}

\begin{proof}[Deduction of Theorems~\ref{thm:product} and \ref{thm:power}]
Include in $S$ the prime two and all primes occurring in the data.
At a given $p$ use a distinct place for each cyclic primary summand
of every $M_I$, taking $r$ large enough and padding with zero
matrices. For a summand of order $p^a$ at $I$ set $b_{ij,v}=a$
for distinct $i,j\in I$ and zero otherwise. A positive minimum
requires each label of $I$ exactly once. There are $\prod_{i\in I}k_i$
choices. For one prescribed nonzero group the maximum over $p$ of
the required numbers of places equals its minimum number of generators.
For Theorem~\ref{thm:power} use one label and put the exponents of $M$
on the respective diagonals. All $\binom{k+2d-1}{2d}$ multisets give
the same group.
\end{proof}

With $d=1$ the general formula allows arbitrary symmetric arrays
of finite abelian groups $M_{ij}$. Decomposing each primary part
into at most $r$ cyclic factors gives
\[
 D_{[1]}\left(\prod_iY_i^{k_i}\right)\simeq
 \bigoplus_i M_{ii}^{\oplus\binom{k_i+1}{2}}
 \oplus\bigoplus_{i<j} M_{ij}^{\oplus k_i k_j}.
\]

\paragraph{Four labels in dimension two.}
For the example above take $r=2$ and $S=\{2,3\}$. Make all diagonals
zero. At the two places over $2$ set every off-diagonal entry equal
to $3$. At the two places over $3$ use $0$ and $2$, respectively.
Only multisets with four distinct labels survive. Each gives
$(\ZZ/8\ZZ)^2\oplus\ZZ/9\ZZ$. With multiplicities $(2,1,3,1)$ we
get six copies, one per choice of positions.

\subsection{A variety and its dual}

Voisin \cite[Theorem 1.4]{V} proves that $A$ is a direct summand of a
product of Jacobians if and only if $D_{[1]}(A\times\widehat A)=0$,
where $\widehat A$ denotes the dual. For $g=\dim A$, if a divisor
class $\theta$ has $\deg(\theta^g/g!)=\pm1$, the condition
$D_{[1]}(A)=0$ already suffices \cite[Theorem 1.1]{SS}.
The discussion following that theorem distinguishes the implications
available without such a class. The next result shows that even
vanishing of $D_{[1]}$ on every power of each side separately
does not suffice.

The relation of the least positive scalar factoring through Jacobians
to the first K\"unneth projector and to divided Poincar\'e classes
is also studied in \cite{Proj,Idx}. Our question is how this scalar
can coexist with independently prescribed first failures on the two
sets of powers. We do not use those criteria in the construction.

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:dual}
Let $N>1$ and $d_+,d_-\ge2$ be arbitrary integers. There is a
simple complex abelian variety $A$ with $\End(A)=\ZZ$ such that,
writing $Y_+=A$ and $Y_-=\widehat A$, we have for each sign
$\epsilon$ and all $k\ge1$
\[
 D_{[q]}(Y_\epsilon^k)=0\quad(0\le q<d_\epsilon),\qquad
 D_{[d_\epsilon]}(Y_\epsilon^k)\simeq
 (\ZZ/N\ZZ)^{\oplus\binom{k+2d_\epsilon-1}{2d_\epsilon}}.
\]
Nevertheless, for all $k,m\ge1$,
\[
 D_{[1]}(A^k\times\widehat A^m)\simeq(\ZZ/N\ZZ)^{\oplus km}.
\]
For either variety the least positive integer $n$ for which
multiplication by $n$ factors through a product of Jacobians is $N$.
In particular neither is a direct summand of such a product.
\end{theorem}

For example, set $N=2$, $d_+=2$ and $d_-=3$. The proof allows
$\dim A=18$, using a genus-$15$ curve and three elliptic curves.
Surfaces first give a nonzero obstruction on $A$, whereas on
$\widehat A$ the first one comes from three-dimensional cycles.
On their respective squares the first groups are $(\ZZ/2\ZZ)^5$
and $(\ZZ/2\ZZ)^7$. On $A\times\widehat A$ the mixed Hodge class
of the identity has order two in the cokernel. Neither side can admit a
unimodular divisor class, by the criterion above.

\paragraph{Strategy.}
We keep $d-1$ symplectic planes unchanged at each relevant place.
They test all coefficients below dimension $d$. In dimension $d$
one plane is missing, so pairings of the same endpoints must be
compared by switches. This leaves one possible residue per multiset
and place. To test algebraicity we specialize to a product where the
unchanged planes come from elliptic curves and the remaining edge is
detected by a Jacobian quotient. Section~\ref{sec:dual} applies the
same calculation to two complementary sets of unchanged planes.

\section{A marked specialization}

Write $\Lambda(A)=H_1(A,\ZZ)$ for a complex abelian variety.
For a principally polarized $A$ we use the identification of
$\Lambda(A)$ with its dual supplied by its polarization. Under this
convention the inverse polarization represents the minimal curve
bivector. We use two results of \cite{Li}, stated here in the form
needed for the proof.

\subsection{The obstruction on one quotient}

Put $A_p=\max(1,\max_{i,j,v\mid p} b_{ij,v})$ and
$N=\prod_{p\in S}p^{A_p}$. The following input applies to \emph{any}
$N>1$. Put $D_N=\max_{p^a\parallel N}p^a$. For any genus
$g_C\ge 4^{D_N}-1$, \cite[Theorem 3.3]{Li} supplies a smooth
hyperelliptic curve $C$ of genus $g_C$ with a quotient
\[
 u:J_C\longrightarrow B,\qquad
 u^*\Theta_B=N\lambda_C,\qquad \operatorname{End}(B)=\ZZ,
\]
whose kernel is a free Lagrangian in $J_C[N]$. Here $\lambda_C$
and $\Theta_B$ are principal polarizations. The least positive integer
$m$ such that $[m]_B$ factors through a product of Jacobians is
$N$. In particular
\begin{equation}\label{eq:scalar}
 u\lambda_C^{-1}\widehat u=N\Theta_B^{-1},\qquad
 \operatorname{pr}_{11}\cl(\CH_1(B\times B))=N\ZZ\,\Theta_B^{-1}.
\end{equation}
Here $\operatorname{pr}_{11}$ denotes the mixed K\"unneth component,
identified with a homomorphism $\widehat B\to B$. It is a scalar
multiple of $\Theta_B^{-1}$ since $\End(B)=\ZZ$. Normalizing a curve in $B\times B$ gives two maps
from its Jacobian to $B$. The entry is the composite of the first
map with the polarized adjoint of the second by the formula for the
Abel curve. Sums and negatives of these composites factor through
products of Jacobians, so divisibility follows from the ideal of
such integers. Conversely the diagonal pushforward of the Abel curve
through $u$ supplies the entry $N$. This is the argument of \cite[Lemma 1.2]{Li}.
The same statement holds after tensoring the cycle image with $\ZZ_p$.

\subsection{Specializing a prescribed class}

\begin{lemma}\label{lem:special}
Let $\mathcal A$ be a projective abelian scheme over a smooth
connected complex algebraic base. Given countably many flat
rational homology sections in even degrees on products of its
isogeny quotients defined over the base, choose a very general
point. Every section in the list which is an integral algebraic
class there is an integral algebraic class at every point. We take the products appearing here to be projective
over the base.
\end{lemma}
\begin{proof}
Integrality of a flat section propagates by connectedness.
On each product form all finite fiber products of relative Hilbert
schemes of subschemes of the desired dimension. Use all Hilbert
polynomials and give the terms arbitrary signs. These spaces are
projective over the base \cite[Theorem 5.1]{Nit}. Repetitions allow
every integral cycle to be represented by a signed sum of the
top-dimensional fundamental cycles of the universal fibers.

On a connected component the homology class of that sum is parallel
in the pulled-back local system. To see this even on a singular
parameter space, pass to its reduction and join points by chains
of irreducible curves, normalizing the curves. Over each smooth
curve the ambient abelian scheme is smooth and the subschemes are
flat. Intersecting their fundamental cycles with a fiber gives the
fundamental cycles of the fibers, with multiplicities. Compatibility
of cycle classes with this Gysin map \cite[Sections 10.1 and 19.2]{Ful}
identifies the resulting classes with restrictions of one cohomology
class under Poincar\'e duality. These restrictions are parallel.
Equality with the given section therefore propagates along the chain.

Remove the images of all components which do not dominate.
This removes a countable union of proper closed sets. A remaining
point realizes the asserted implication since a dominating
component maps onto the base.
\end{proof}

\subsection{Real multiplication and two successive specializations}

We give details of the special fiber used in the proof. The first
specialization makes several copies of a smooth hyperelliptic
Jacobian available. The second separates a factor $J_C$ and
$d-1$ elliptic factors inside each copy.

Use \cite[Lemma 4.1 and Corollary 4.2]{Li} with $r,l,S$.
Its field $H$ is cyclic of degree $r$, totally real and split at
$S$. Its smooth central curve $C_0$ and the positive number of
copies $t_0$ are fixed before the pointed hyperelliptic tail $F$
is chosen. For any such $F$ of genus at least two marked at a
Weierstrass point, a family of principally polarized Jacobians
with self-adjoint $O$-action specializes to
\[
 J_{C_0}\times J_F^{t_0}.
\]
On a very general smooth fiber $J$ its Hodge group is the connected
symplectic centralizer of $H$, also after finite level marking.
We use the full family on the Hurwitz component in that result.
Its connected monodromy is unchanged by restricting to a dense
open or passing to a finite level cover. The very general endomorphism ring
is $O$. At each $v\mid p\in S$ the
central lattice is a unimodular symplectic lattice of at least
$l$ planes. On the copies of the tail the place idempotent acts
by a nonzero symmetric idempotent
$E_v\in\operatorname{Mat}_{t_0}(\ZZ_p)$ on the copy indices
and by the identity on the curve homology. In particular
$W_v=E_v\ZZ_p^{t_0}$ is unimodular for the dot product.
For clarity, in the proof of that lemma $t_0=(c-1)/2$ for a prime
$c$, and $G_0\subset\FF_c^\times$ has index $r$. Copy vectors are
indexed by nonzero residues up to sign. A period indexed by
$j\in\FF_c^\times$ acts independently of $F$ by
$w_i\mapsto\sum_{t\in G_0}w_{i+tj}$, where
$w_{-i}=-w_i$ and $w_0=0$. The matrix is integral also at two.

Choose elliptic curves $E_1,\ldots,E_{d-1}$ with complex multiplication
by the full ring of integers of an imaginary quadratic field split at
every $p\in S$. Such a field is obtained by adjoining the square root
of a negative integer congruent to one modulo eight and modulo all
odd primes in $S$. Repetition of the same elliptic curve is allowed.
We now arrange the second specialization
\begin{equation}\label{eq:fiber}
 J_{C_0}\times J_F^{t_0}\ \leadsto\
 J_*:=J_{C_0}\times
 \left(J_C\times\prod_{a=1}^{d-1}E_a\right)^{t_0}.
\end{equation}
When $d=1$ take $F=C$ and regard the second base as a point. Otherwise join $C,E_1,\ldots,E_{d-1}$
in a chain, using distinct ramification points for the two attachments
on each interior component. Use the hyperelliptic involution on $C$
and negation on each elliptic curve. Mark an unused ramification
point of $C$. The resulting double cover of a chain of rational
curves is admissible. The involution acts by $(-1,-1)$ at every
node. The target is stable with $2(g_C+d-1)+2$ remaining branch marks. All nodes admit
independent smoothings. Indeed the local
equations are $xy=t$, $X=x^2$, $Y=y^2$, $XY=t^2$.
Take a smooth connected \'etale chart through this point in the
stack of balanced double covers. By \cite[Theorems 3.0.2 and 4.3.2,
Corollary 3.0.5]{ACV} the map to stable pointed targets is flat
and quasi-finite, so the chart dominates the configuration space
on the smooth locus. The smooth source curves are hyperelliptic
of genus $g_C+d-1$, with a marked Weierstrass point.
Restrict to compact type. The relative Jacobian is an abelian
scheme and at the chain its canonical polarization is the product
polarization, by normalization at the separating nodes
\cite[Sections 1.1 and 1.3]{MO}. Taking
$t_0$ copies with the fixed integral action on the indices gives
\eqref{eq:fiber}. The central factor stays constant.

Here and below a finite marking amounts to passing to a connected
component of a full level cover through the chosen lift. It is
finite \'etale and surjective. In particular a prescribed subgroup
of $J_*[N]$ can be transported on this cover. Stability under $O$
persists since the action on torsion is locally constant. The
marking is a frame of the finite \'etale group scheme, also at
level two. Work on smooth quasi-projective charts with projective
abelian schemes. Each translation quotient by a marked subgroup
exists \cite[Tag 07S7]{Stacks} and is projective over the base.
Indeed multiplication by $N$ descends to a finite map back to the
original scheme, since the descended map is proper with finite fibers.

\paragraph{Matching the marked fibers.}
Choose the points in reverse order. First mark the subgroups of
Section~3 on the family \eqref{eq:fiber} and choose $F$ very general
there for Lemma~\ref{lem:special}. Use the same representatives
of the signed copy indices in both families. The period matrices
above and the fixed central action then give an $O$-equivariant
polarized identification $\iota$ from the special fiber of the
first family to $J_{C_0}\times J_F^{t_0}$ in the second. Pull back
each marked kernel by $\iota$ and pass to the level component through
this marking in the first family. On the common fiber the induced
quotient isomorphisms satisfy $\bar\iota_i j_i^{(1)}=j_i^{(2)}\iota$.
Now choose $J$ very general in the first family, both for its Hodge
group and for Lemma~\ref{lem:special}.

The rational sections used here
are the rational combinations of products of the pairings defined
in \eqref{eq:tensor} below. They are defined over both marked bases
and agree at the common fiber, since each pairing is constructed
from the $O$-action, the principal polarization and the marked
quotients. There are countably many of them, even as the number
of factors varies. Thus any such integral algebraic class on $J$'s
quotients specializes with its coefficients unchanged to the
corresponding quotients of $J_*$. We do not need the generic Hodge group of the
second family.

\section{The quotient lattices and the classes supplied by curves}

\subsection{Choosing the kernels}

We describe $l$ isogenies $j_i:J\to Y_i$ by prescribing enlargements
of the lattice $\Lambda(J_*)$ at each prime $p\in S$ on the last
fiber of \eqref{eq:fiber}. Write $\Lambda_p=\Lambda(J_*)\otimes\ZZ_p$.
A lattice between $\Lambda_p$ and $p^{-A_p}\Lambda_p$ defines a
subgroup of $J_*[p^{A_p}]$ by reduction modulo $\Lambda_p$.
Take the direct sum over $p\in S$, without changing the lattice
at any other prime. Carry the resulting subgroups back to $J$ by
the markings above. All choices at $p$ are made separately on the
orthogonal summands cut out by the idempotents for $v\mid p$.
This makes all the kernels $O$-stable.

Fix $v\mid p$, put $A=A_p$, and suppress $v$ in $b_{ij,v}$.
We use three orthogonal parts of the lattice.

\paragraph{The central factor.}
Choose $l$ symplectic planes with bases $e_k,f_k$ on the central
summand at $v$. For label $i$, replace the basis on plane $k$ by
\[
 p^{-b_{ik}}e_k,\quad p^{-u_{ik}}f_k,\qquad
 u_{ik}=\begin{cases}0&i=k,\\ A&i\ne k.\end{cases}
\]
On every unused plane enlarge both directions by $p^{-A}$.
In the resulting lattices for $i,j$ the inverse polarization tensor
has minimum coefficient valuation
\begin{equation}\label{eq:central}
 \min_{1\le k\le l}\{b_{ik}+u_{jk},u_{ik}+b_{jk}\}=b_{ij}.
\end{equation}
Indeed $k=j$ gives the required first sum, $k=i$ gives the second,
and each remaining sum is at least $A$. On a single position the
same calculation applies to the bivector without doubling it.
In particular, $k=i$ realizes $b_{ii}$ also for a loop. The unused
planes contribute valuation $2A$.

\paragraph{The copies of $J_C$.}
Enlarge by the kernel of $u$ on every copy, identically for all
labels. More precisely the new lattice before taking the $v$-summand
is $(u_*^{-1}\Lambda(B))^{t_0}\otimes\ZZ_p$, using the rational
inverse on first homology.
It is stable under all the integral copy matrices. At this
special fiber the map $u^{\times t_0}$ therefore descends through
the quotient on this block. The pushed inverse polarization has
all coefficients divisible by $p^A$ by \eqref{eq:scalar}, also
after insertion of $E_v$. These are the maps we shall use to
exclude extra algebraic classes.

\paragraph{The copies of each $E_a$.}
The two conjugate idempotents of
$\operatorname{End}(E_a)\otimes\ZZ_p=\ZZ_p\times\ZZ_p$
give isotropic lines with paired generators $e,f$. The lattice
at this place is
\[
 W_v\otimes_{\ZZ_p}(\ZZ_p e\oplus\ZZ_p f).
\]
Choose $z,w\in W_v$ with $z\cdot w=1$, possible by unimodularity.
Keep the symplectic plane spanned by $z\otimes e,w\otimes f$
unchanged and enlarge its orthogonal complement by $p^{-A}$ on
both axes, identically for all labels. This choice does not require
a vector of unit norm at two. The projection of this plane onto
the lattice of $E_a$ is given by the rows $w^t,z^t$ on the two
lines, respectively, extended by zero on the other places.
Indeed the two parts of the orthogonal complement have first
coordinates in $W_v\cap w^\perp$ and second coordinates in
$W_v\cap z^\perp$. Both rows, separately or together, are induced
by homomorphisms
with $\ZZ_p$ coefficients. They kill the enlarged complement and
factor through each quotient over $\ZZ_p$.

More explicitly, for the quotient $Y_{i,*}=J_*/K_i$ and a target
abelian variety $R$ we use the exact sequence
\[
 0\longrightarrow\Hom(Y_{i,*},R)\longrightarrow\Hom(J_*,R)
 \longrightarrow\Hom(K_i,R).
\]
The last group is finite since $K_i$ is killed by $N$. Tensoring
with $\ZZ_p$ is exact and removes the prime-to-$p$ part. If the
enlarged lattice is $\Lambda'_{i,p}$, restriction to the remaining
kernel sends $x+\Lambda_p$ to the image of $x$ modulo
$\Lambda(R)\otimes\ZZ_p$ for $x\in\Lambda'_{i,p}$. This is the usual
torsion description for integral maps, extended by reduction modulo
$p^{A_p}$ to maps with $\ZZ_p$ coefficients. Thus the vanishing
on the enlarged complement and integrality on the unchanged plane
give the required descent. This also applies to
the maps $E_v u^{\times t_0}$ on the copies of $J_C$.

There are now $d-1$ unchanged planes at each place, one from
each elliptic component. On their orthogonal complement the
minimum valuation on any pair of labels is exactly $b_{ij,v}$.
The central planes attain this value, the $J_C$ part contributes
at least $A$, and the enlarged elliptic complements contribute
at least $2A$. These assertions are lattice calculations and
remain true by parallel transport. The separate abelian factors
are used as varieties only after specialization.

\subsection{The rational pairings}

At the very general point $J$ is simple and
$\operatorname{End}(J)\otimes\QQ=H$. Its quotients $Y_i$ are
simple and have the same rational endomorphism algebra. Each
contains the maximal order $O$ in its endomorphism ring, so
equality holds. Let $\lambda$ be the principal polarization
of $J$. Order the positions $T$ of $X$. For $x\in H$ let
$\alpha_{st}(x)$, $s\le t$, be the homological pairing with
coordinate
\begin{equation}\label{eq:tensor}
        j_{i(s)}\, x\,\lambda^{-1}\widehat j_{i(t)} .
\end{equation}
For distinct positions this is a mixed tensor. On a single
position it is the bivector associated to the alternating
matrix, with the identification given by
$a\wedge b\mapsto a\otimes b-b\otimes a$. For coefficient one
on an unchanged plane, the respective expressions are
\[
 e_s\wedge f_t+e_t\wedge f_s\quad(s<t),
 \qquad e_s\wedge f_s\quad(s=t).
\]
We use the exterior algebra of first homology with its Pontryagin
product. By the symplectic first fundamental theorem \cite{W},
products of $q$ such pairings span the rational Hodge classes in
dimension $q$. Indeed after splitting $H$ the Hodge group acts
as the product of the symplectic groups of the embedding spaces.
The invariant tensors in each space are spanned by complete
pairings. Passing to exterior powers over characteristic zero
and taking the embedding idempotents gives the assertion by
descent. The cohomological version gives generation by divisors
as in \cite[Corollary 4.2]{Li}.

\subsection{The algebraic sublattice}

For a bivector $\alpha$ set $\alpha^{[m]}=\alpha^m/m!$ in the
rational exterior algebra. Its coordinates are integral for any
integral bivector, as is seen by expanding in elementary wedges.
Let $L_q$ be the $\ZZ$-span of products of these divided powers
of $\alpha_{st}(x)$ of total weight $q$, using $x$ in a $\ZZ$-basis
of $O$. The span is independent of the basis, also after base
change to $\ZZ_\ell$, by the divided power binomial formula.

Every class in $L_q$ is algebraic. On a pair of distinct positions
push the Abel curve of $J$ by $(j_{i(s)}x,j_{i(t)})$ and subtract
its two axis classes. This gives \eqref{eq:tensor} because the
Abel curve represents the inverse principal polarization.
On one position push by $j_i z$ for $z\in O$ to obtain the
coefficient $z^2$. The additive span of squares contains $2O$
by expanding $(1+z)^2$, and squaring is surjective modulo $2O$
because $2$ splits completely. Thus every coefficient in $O$ is
represented integrally, as in \cite[Section 6]{Li}.

Divided powers for the Pontryagin product are treated more generally
in \cite[Theorem 1.6 and Corollary 1.7]{MP}. For a curve class obtained from a smooth curve by a morphism
to $X$, its $m$th divided power is the pushforward of the
fundamental class of the $m$th symmetric product under addition.
Indeed the map from the ordered product to the symmetric product
has degree $m!$. Normalization and the binomial formula, including
$(-\alpha)^{[m]}=(-1)^m\alpha^{[m]}$, give the assertion for
integral combinations. Ordinary Pontryagin products preserve
algebraicity. In particular $L_q$ has full rank in the integral
Hodge lattice, denoted below by $I_q$.

\section{Integral Hodge classes in the rational span}

We compute $I_q/L_q$ for $1\le q\le d$ prime by prime. At each
prime this is the saturation quotient of $L_q$ in integral
homology, since $I_q$ is the intersection of its rational span
with that homology lattice. More explicitly, for
$P_q=H_{2q}(X,\ZZ)$ the Smith normal form gives
\[
 I_q/L_q=(P_q/L_q)_{\rm tors},\qquad
 I_q\otimes\ZZ_p=(L_q\otimes\QQ_p)\cap(P_q\otimes\ZZ_p).
\]

\subsection{Primes outside \texorpdfstring{$S$}{S}}

At $\ell\notin S$ the $j_i$ are isomorphisms of local lattices.
For a factor $R=O_v$ of $O\otimes\ZZ_\ell$, the corresponding summand
$e_v(\Lambda(J)\otimes\ZZ_\ell)$ is finite free over $R$, since
it is torsion-free over this discrete valuation ring. Work on this
orthogonal summand. Write $\delta$ for a generator of the
different of $H_v/\QQ_\ell$. Set $\tau(x)=\operatorname{Tr}_{H_v/\QQ_\ell}(\delta^{-1}x)$.
The definition of the inverse different identifies $R$ with its
$\ZZ_\ell$-dual by $y\mapsto\tau(y\,\cdot)$. For the lattice $M$
on this summand and its alternating form $\psi$, define $C$ by
\[
       \tau(aC(u,w))=\psi(au,w)\quad(a\in R).
\]
Self-adjointness makes $C$ bilinear over $R$. It is skew and hence
alternating since $R$ is torsion-free. It is perfect because
\[
 \Hom_R(M,R)\xrightarrow{\ \tau\circ-\ }
       \Hom_{\ZZ_\ell}(M,\ZZ_\ell)
\]
is an isomorphism by freeness, and sends the adjoint of $C$ to that
of $\psi$. Thus there is an orthogonal
decomposition into symplectic $R$-planes, with at least $d$ planes
at every place. Indeed at a split prime in $S$ the $d-1$
elliptic planes and at least one plane from $J_C$ already give
this bound, since $W_v\ne0$. The rank over $H_v$ is independent
of the place because $H_1(J,\QQ)$ is an $H$-vector space.

On one such plane, evaluate the inverse polarization of coefficient
$x\in R$ on dual vectors on its two axes. Identifying their
duals via the normalized trace gives, up to sign,
\[
                \operatorname{Tr}_{H_v/\QQ_\ell}
                         (\delta^{-1}xyz),\qquad y,z\in R .
\]
Taking $z=1$ realizes any $\ZZ_\ell$-linear functional on $R$.
Use a basis adapted to the places above $\ell$. To extract a
given divided monomial assign each occurrence of a pairing to a
distinct plane at that place. On that plane use just the two
specified positions and the functional dual to the desired basis
element. No pairing connects different planes. Repeated occurrences
give exactly the factorial canceled by the divided power.
This reads the coefficient up to sign, proving both independence
and saturation, even at ramified primes.

\subsection{The first possible denominators at a split prime}

Fix $p\in S$ and take the idempotent basis of
$O\otimes\ZZ_p=\prod_{v\mid p}\ZZ_p$. Write
$\alpha_{st,v}$ for the pairing with coefficient the $v$-idempotent.
At each $v$ there are $d-1$ unchanged planes. For $q<d$ the preceding
coefficient test uses only such planes and proves saturation.
For $q=d$ it still works for every monomial using two or more
places, since no place then requires more than $d-1$ planes.
These coefficients can be subtracted integrally.

Fix one place $v$ and one multiset $D$ of $2d$ endpoints.
First homology over $\ZZ_p$ splits integrally by position and
place. Its exterior algebra thus splits by the degrees in those
summands, so different single places or different $D$ cannot
cancel. This is a statement about the ambient lattice alone. Abbreviate
$b_{i(s)i(t),v}$ by $b_{st}$. Let $G$ range over multisets of
$d$ unordered pairs, including loops, with endpoints $D$. If
$n_{st}(G)$ is the multiplicity of the pair $st$, put
\[
 U_G=\prod_{s\le t}\alpha_{st,v}^{[n_{st}(G)]}.
\]

\begin{lemma}\label{lem:cong}
The $U_G$ are independent over $\QQ_p$.
The class $\sum_G x_G U_G$ with $x_G\in\QQ_p$ is integral exactly when
\begin{equation}\label{eq:cong}
 x_G-x_{G'}\in\ZZ_p\quad\text{for all }G,G',
 \qquad p^{b_v(D)}x_G\in\ZZ_p\quad\text{for all }G .
\end{equation}
\end{lemma}
\begin{proof}
Choose an edge $st$ of $G$. Evaluate each of its other $d-1$
edges on a distinct unchanged plane. For the last edge evaluate
on two axes attaining \eqref{eq:central} in the remaining part.
The resulting coefficient is $p^{b_{st}}x_G$ up to a unit.
Only that multiset of edges contributes, with the divided
factorials canceled. This proves independence and gives the
necessary divisibility for each edge of $G$.

For $d\ge2$, to compare pairings keep $d-2$ edges on distinct unchanged planes
and use the last unchanged plane for a switch
\[
          (i,j),(k,l)\quad\longleftrightarrow\quad(i,l),(k,j).
\]
For a nontrivial switch $i\ne k$ and $j\ne l$. On this plane
the coefficient at $e_i,f_j,e_k,f_l$ in that order is the
difference of the two coefficients, up to a common sign. There
are just two matchings of the two $e$'s with the two $f$'s.
The second ordering $(1,4,3,2)$ has negative sign.
If two edges coincide their two orderings cancel the divided
factorial, so there is no factor of two. Any two pairings are
connected by switches. Temporarily distinguish the endpoints
and create each desired pair by switching the two current edges
containing its endpoints, then proceed on the remaining set.
Switches that leave the unordered edge multiset unchanged may be
discarded. For $d=1$ there is only one pairing. Since every pair
of endpoint occurrences can appear on some edge, the required
conditions follow. In particular the edge realizing the minimum
need only occur in one pairing, since the differences are integral.

Conversely it suffices to show the integrality of
$p^{-b_v(D)}\sum_G U_G$. The sum is the coefficient of the
monomial of multidegree $D$ in
\[
       \left(\sum_{s\le t} z_sz_t\alpha_{st,v}\right)^{[d]} .
\]
The restriction of the bivector in parentheses to the unchanged
planes is a sum of $d-1$ decomposable bivectors. Each is the
product of $\sum_t z_t e_t$ and $\sum_t z_t f_t$ on its plane.
The $d$th divided power of their sum is therefore zero.
Every remaining contribution to that coefficient uses at least
one edge on the orthogonal complement, supplying divisibility
by $p^{b_v(D)}$. More explicitly, each coordinate is a Pfaffian, an integral
signed sum over matchings. A term with a complementary pair in
multidegree $D$ uses two actual occurrences in $D$ and so has
the stated divisibility before summation. No division is needed,
even when $p\le d$.
\end{proof}

\paragraph{The first switch.}
For $d=2$ and $D=(i,i,j,j)$ with $i\ne j$, the two monomials are
$\alpha_{ii,v}\alpha_{jj,v}$ and $\alpha_{ij,v}^{[2]}$.
On the unchanged plane their coefficients at $e_i,f_i,e_j,f_j$
are $1$ and $-1$, respectively. If
$b=\min(b_{ii},b_{ij},b_{jj})$, the sum of the monomials divided
by $p^b$ therefore realizes the common residue. Replacing the
divided square by the ordinary square would change the test at $2$.

For general $D$, sending a coefficient tuple to the common residue
$x_G\bmod\ZZ_p$ identifies this local quotient with
$p^{-b_v(D)}\ZZ_p/\ZZ_p$. This proves \eqref{eq:answer} for
$I_d/L_d$. It remains essential to check whether any nonzero
residue can be algebraic.

\section{Detecting the coefficient of an algebraic cycle}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:pair}]
Let $\gamma$ be the integral class of an algebraic $d$-cycle on
$X$. Its rational expression in products of the pairings
\eqref{eq:tensor} specializes to the marked quotients of $J_*$
by Lemma~\ref{lem:special} and \eqref{eq:fiber}. Fix $p\in S$
and $v\mid p$. Change basis over $\QQ_p$ to the idempotents
only after specialization. We shall show that the coefficient
$x_G$ of each monomial $U_G$ at this place belongs to $\ZZ_p$.

Choose one of the $d$ edges of $G$ as the last edge. Assign the
other $d-1$ edges bijectively to the elliptic factors. For an
edge $st$ assigned to $E_a$, take the projection onto the first
line of the unchanged plane at $v$ from position $s$ and the
projection onto the second line from position $t$, adding the
two maps to $E_a$. For a loop take both maps from its one
position. These maps were constructed using the two complex
multiplication idempotents. They send the indicated pairing
to the fundamental bivector of $E_a$. All maps vanish on the
central part and on other elliptic components.

For the last edge $s't'$ push the $J_C$ copies of position $s'$
to $B^{t_0}$ using $E_v u^{\times t_0}$, and those of position
$t'$ to a second copy of $B^{t_0}$ by the same prescription.
For a loop use both maps on the same position. The projection to
these two blocks kills all the elliptic planes and the central
part. This gives a homomorphism with $\ZZ_p$ coefficients to
\[
       \prod_{a=1}^{d-1}E_a\times B^{t_0}\times B^{t_0}.
\]
After pushforward intersect each elliptic factor with its origin
and take the mixed entries between the two blocks of copies of $B$.

\paragraph{An integral test at finite precision.}
Write $F$ for the resulting $p$-adic homomorphism and $Z$ for the
target. The class $\gamma_*$ on the special fiber is integral and
algebraic. Choose an actual homomorphism $F_0$ congruent to $F$
modulo $p^A$ in the completed Hom group, with $A=v_p(N)$.
Such a lift exists by reduction of a finite free abelian group.
On $H_{2d}$ the pushforward is the $2d$th exterior power of the
map on $H_1$. Its entries are integral polynomials, so
\begin{equation}\label{eq:precision}
         F_*\gamma_*\equiv F_{0,*}\gamma_*
               \pmod {p^A H_{2d}(Z,\ZZ_p)} .
\end{equation}
Throughout, $F_*$ on homology denotes the exterior power in the
relevant degree. The congruence is
applied to the integral class before any decomposition into terms
with possible denominators.

Refined pullback at the elliptic origins selects the coefficient
of their product fundamental class \cite[Chapter 6]{Ful}.
Projecting to pairs of copies of $B$ and subtracting their axes
extracts the mixed entries. These operations are integral on
homology and preserve algebraicity for the actual map $F_0$.
Thus by \eqref{eq:scalar} every such entry for $F_0$ is divisible
by $p^A$. By \eqref{eq:precision} the same divisibility holds for
$F$ in the ambient homology lattice. In principal coordinates
$\Theta_B^{-1}$ is primitive, so on its scalar line this means
divisibility by $N$ over $\ZZ_p$.

\paragraph{Extraction without cross terms.}
Let $h_1,\ldots,h_d$ be the assigned edges, with $h_d$ last.
Put $Q_a=[E_a]$ and $W=H_1(B^{t_0}\times B^{t_0},\ZZ_p)$.
For any edge $h$ and place $v'\mid p$ we have, in compatible
orientations,
\begin{align}
 F_*\alpha_{h,v'} &=
 \delta_{v'v}\!\sum_{\substack{1\le a<d\\ h_a=h}}Q_a
       +\beta_{h,v'},\qquad \beta_{h,v'}\in\bigwedge^2 W ,
 \label{eq:block}\\
 \pi_{\rm mix}\beta_{h,v'}&=\delta_{v'v}\,\mathbf 1_{h=h_d}\,N E_v .
 \label{eq:mix}
\end{align}
Here $\pi_{\rm mix}$ is the mixed matrix between the two $B$-blocks
in principal coordinates. The source tensor is block diagonal in
the central, Jacobian and individual elliptic parts. Each elliptic
part maps to just one elliptic target, the Jacobian part maps into
$W$, and the central part maps to zero. This rules out all terms
between distinct elliptic blocks or between an elliptic block and
$W$, even for repeated isomorphic elliptic curves.

Only the assigned positions can supply the two lines on $E_a$,
with scalar $w^tE_vz=1$. Similarly the mixed entry forces one
vector from each of the positions on the last edge, or both
vectors from their common position in the case of a loop.
All other places are killed by orthogonality of the idempotents.

Since $Q_a^2=0$, after taking the coefficient of
$Q_1\cdots Q_{d-1}$ there remains exactly one $\beta$. Its axis
terms vanish under $\pi_{\rm mix}$. Thus the only surviving
monomial is $U_G$, including when $d=1$ and the elliptic product
is empty. If an edge occurs $n$ times, its assignments to the
specified blocks occur in $n!$ orders, canceling its divided
factorial. This calculation acts on the whole class and requires
no algebraic projector onto an arbitrary multidegree.

In principal coordinates on $B$ the resulting matrix is
\[
             x_G N E_v
\]
up to an overall orientation sign. Indeed
$u\lambda_C^{-1}\widehat u=N\Theta_B^{-1}$ and
$E_vE_vE_v^t=E_v$. For a loop the mixed tensor of the pushed
bivector has the same normalization as the diagonal of the
minimal curve class. On a symplectic plane its mixed part is
$e_1\wedge f_2+e_2\wedge f_1$, with coefficient one also at $2$.
The matrix is in
$N\operatorname{Mat}_{t_0}(\ZZ_p)$ by \eqref{eq:precision}.
A nonzero integral idempotent has a unit entry, since divisibility
by $p$ would imply divisibility by all powers of $p$. Hence
$x_G\in\ZZ_p$. In detail, for a unit entry $(E_v)_{ij}$ the test gives
$Nx_G(E_v)_{ij}\in p^A\ZZ_p$ and $v_p(N)=A$. The entry may be
off the diagonal.

We have proved that the algebraic image equals $L_d$ locally
at every prime. Indeed $\cl(\CH_d(X))/L_d$ is finite and all its
primary parts vanish, so equality holds over $\ZZ$. The multidegree
decomposition also descends to the quotient because $L_d$ is
generated by homogeneous elements and $I_d$ is its saturation. For $q<d$ saturation
already gives $L_q=I_q$, with $q=0$ represented by a point.
The congruences of Lemma~\ref{lem:cong} now yield
\eqref{eq:answer} by primary decomposition.
\end{proof}

\subsection{Integral representatives and maps between powers}

The common residues give explicit global generators. For $a\in O$
and position variables $z=(z_t)$ put
\[
 \Phi_X(a,z)=\left(\sum_{s\le t}z_sz_t\alpha_{st}(a)\right)^{[d]}.
\]
If $b=b_v(D)>0$, choose $a\in O$ lifting the place idempotent
modulo $p^b$ in $O\otimes\ZZ_p$. Such a lift exists by reduction
modulo $p^bO$. Then
\[
                 p^{-b}[z^D]\Phi_X(a,z)
\]
is integral and generates the $(D,p,v)$ summand of \eqref{eq:answer}.
Indeed the numerator is congruent to $\sum_G U_G$ modulo
$p^b(L_d\otimes\ZZ_p)$ by the divided power expansion in a basis.
Apply Lemma~\ref{lem:cong} at $p$. At all other primes the displayed
class already lies in the local span of $L_d$. This argument also
proves independence of the lift in the quotient.

\begin{corollary}\label{cor:functor}
For the one-label construction proving Theorem~\ref{thm:power}, one may
choose the identifications on all powers so that
\[
 D_{[d]}(Y^k)\simeq \Gamma^{2d}(\ZZ^k)\otimes_{\ZZ} M
\]
intertwines pushforward by every integer matrix $P:Y^k\to Y^m$
with $\Gamma^{2d}(P)\otimes 1$. Here
$\Gamma^n(V)=(\operatorname{Sym}^n(V^\vee))^\vee$ for finite free $V$.
\end{corollary}
\begin{proof}
Fix the primary decomposition and one lift per nontrivial place
independently of $k$ and $D$, possible because there is just one
label. The bivector inside $\Phi$ is the image of the single-copy
bivector by the column of multipliers $z_t$, as an identity of
polynomials. Thus $P_*\Phi_{Y^k}(a,z)=\Phi_{Y^m}(a,Pz)$.
The coefficient from $D$ to $D'$ is $[z^D](Pz)^{D'}$, precisely
the matrix in the basis dual to monomials. In particular the matrix is integral even if $p$ divides
$(2d)!$. The generators just constructed give the asserted isomorphism.
\end{proof}

\paragraph{Checking the normalization on a diagonal.}
Let $\Delta:Y\to Y^2$ be the diagonal and $\mu:Y^2\to Y$ addition.
On one cyclic summand the basis in two positions is indexed by
$(i,2d-i)$ for $0\le i\le2d$. The coefficient rule gives
\[
 \Delta_*(1)=(1,\ldots,1),\qquad
 \mu_*((c_i)_{i=0}^{2d})=\sum_{i=0}^{2d}\binom{2d}{i}c_i .
\]
Their composite is multiplication by $2^{2d}$ as required by the
action of $[2]$ on $H_{2d}$. For instance, when $d=1$ the addition map $Y^2\to Y$ sends the
mixed generator at any place to twice the corresponding generator
on $Y$. This is the coefficient of $z_1z_2$ in $(z_1+z_2)^2$.

\clearpage
\section{Independent first failures on a variety and its dual}\label{sec:dual}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
Set $a_+=d_+-1$ and $a_-=d_--1$. Choose $C,u,B$ for this $N$
as in \eqref{eq:scalar}, including when $N$ is odd. Write $T_+$ and
$T_-$ for products of $a_+$ and $a_-$ elliptic curves, respectively,
each with complex multiplication by a maximal order split at all
primes dividing $N$. Use the chain of Section~2 with all these
elliptic components and $C$. Here we need only the hyperelliptic
family, with special Jacobian
\[
                   J_*=J_C\times T_+\times T_- .
\]
Use the full chart of balanced covers, marking at level $N$ through
the point with subgroup
\[
               K_*=\ker u\times 0\times T_-[N].
\]
On the smooth locus the family is pulled back from the universal
curve over the hyperelliptic moduli stack. The chart dominates that
stack in genus $g_C+a_++a_-$. Its connected monodromy is the full
symplectic group \cite[p.~570]{MO}. Indeed one may restrict the
dominant generically finite map to a finite \'etale map over an open,
and ordering branch points and adding the marking preserve the
connected closure. The very general Hodge group is therefore
symplectic by \cite[Section 5, Theorem 1]{A}. In particular the
very general $J$ is simple with endomorphism ring $\ZZ$.

\paragraph{The two maps.}
Over this marked base use $j_+:J\to A=J/K$. Let $r:A\to J$ be
induced by $[N]_J$, so that $rj_+=[N]_J$ and $j_+r=[N]_A$.
With $\lambda$ the principal polarization on $J$, set
$j_-=\widehat r\lambda:J\to\widehat A$. Then
\[
 \widehat j_+j_-=N\lambda,\qquad
 j_+\lambda^{-1}\widehat j_-=N\,1_A.
\]
In particular $j_-$ is an integral isogeny. Its kernel is the
orthogonal complement of $K$ in $J[N]$ for the Weil pairing of
$\lambda$. Indeed $r(A[N])=K$, since for $y\in K$ one can take
$Nx=y$ and use $j_+x\in A[N]$. Now $\ker j_-\subset J[N]$ by
the first identity. By functoriality and perfection of the pairing,
for $z\in J[N]$ the element $\widehat r\lambda(z)$ vanishes exactly
when $\lambda(z)$ pairs trivially with $r(A[N])$.

Identify $A_*$ with
$B\times T_+\times T_-$ and its dual via the product principal
polarization. On this fiber the two maps are exactly
\[
             j_{+,*}=(u,1,[N]),\qquad j_{-,*}=(u,[N],1).
\]
Indeed the proposed second map, with the target identified via
the special polarization, satisfies $\widehat j_+j_-=N\lambda$
since $\widehat u\Theta_B u=N\lambda_C$. This determines it
uniquely because $\widehat j_+$ is invertible over $\QQ$. The principal polarization used
for this identification is required only on the special fiber.
On a very general fiber both quotients have endomorphism ring $\ZZ$.
Apply Lemma~\ref{lem:special} simultaneously to the rational pairing
expressions on the two sets of powers and to the mixed multiples of
$1_A$ on $A\times\widehat A$. The latter class is flat, also seen
by dividing the second identity above by $N$ over $\QQ$.

\paragraph{The two sets of powers.}
For either sign the rational Hodge classes on a power are spanned
by products of the pairings $\alpha_{st}(1)$ as in Section~3. The Abel curve and its
symmetric products supply $L_q$. At $p\nmid N$ the lattice maps
are invertible. For $p^e\parallel N$ the coefficients of the two
inverse polarization tensors pushed forward from $J_*$ are
\[
 \begin{array}{c|ccc}
                  & B & T_+ & T_-\\ \hline
     j_+          & N & 1 & N^2\\
     j_-          & N & N^2 & 1
 \end{array}
\]
in principal coordinates. Thus sign $\epsilon$ has $d_\epsilon-1$
unchanged planes. On the complement the minimum valuation is $e$,
attained on any symplectic plane of $B$. Such a plane replaces
the central plane in the necessity argument of Lemma~\ref{lem:cong}.
The switch and divided power arguments use only the unchanged planes
and the complementary divisibility. Hence saturation holds below
$d_\epsilon$ and at $d_\epsilon$ gives one cyclic residue of order
$p^e$ per multiset. The algebraicity test of Section~5 uses the
elliptic components of $T_\epsilon$ for all but the last edge and
the projection to $B$ for the last edge. The mixed scalar is now
$Nx_G$, so \eqref{eq:scalar} again forces $x_G\in\ZZ_p$. This proves
the asserted pure-power formulas by primary decomposition.

\Needspace{11\baselineskip}
\paragraph{The mixed curve class.}
The integral mixed Hodge lattice on $A\times\widehat A$ identifies
with $\Hom(\widehat{\widehat A},A)=\ZZ\,1_A$ by the duality of
first homology and the equivalence between homomorphisms of complex
abelian varieties and morphisms of their integral Hodge structures
on first homology. The Abel curve pushed by $(j_+,j_-)$, with its
axis classes subtracted, gives $N\,1_A$. If $n\,1_A$ is algebraic,
specialize it and project to $B\times\widehat B$. In principal
coordinates this yields $n\Theta_B^{-1}$, so $N\mid n$ by
\eqref{eq:scalar}. In particular the mixed class of the identity has exact order $N$
in the obstruction group.

For clarity, projecting to each pair of opposite signs and discarding
its two axes induces the map
\[
 D_{[1]}(A^k\times\widehat A^m)\longrightarrow
             \bigoplus_{s=1}^k\bigoplus_{t=1}^m\ZZ/N\ZZ.
\]
The inclusions of the pairs at the origins split this map. Its
kernel vanishes by Proposition~\ref{prop:bound}, because the pure
curve groups vanish on both sets of powers and three positive
homological degrees cannot sum to two.

Finally, a factorization of $n\,1_A$ through a product of Jacobians
writes it as a sum of composites $fh$ with
$h:A\to J_D$ and $f:J_D\to A$. Each composite is represented by
the mixed part of the Abel curve of $D$ under
$(f,\widehat h\lambda_D)$. Hence $N\mid n$, and $j_+r=[N]_A$
attains the bound. Duality preserves factorizations through products of Jacobians,
so the least integer for the dual is also $N$.
\end{proof}

\paragraph{A check using the polarizations.}
The absence of a unimodular divisor here can be checked independently
of the cycle calculation. Put
$\beta_\epsilon=j_\epsilon\lambda^{-1}\widehat j_\epsilon$.
As the pullback of the dual principal polarization under
$\widehat j_\epsilon$, this is a polarization on $Y_{-\epsilon}$.
Its type is
\[
 \left(\underbrace{1,\ldots,1}_{a_\epsilon},
       \underbrace{N,\ldots,N}_{g_C},
       \underbrace{N^2,\ldots,N^2}_{a_{-\epsilon}}\right).
\]
Indeed the elementary divisors are constant in the integral local
systems, and the table above computes them on the special fiber.
The two polarizations satisfy $\beta_+\beta_-=N^2\,1_A$ by the
two isogeny identities. Each is primitive since $a_\epsilon\ge1$.
As $\End^0(A)=\QQ$, the group $\Hom(Y_{-\epsilon},Y_\epsilon)$
has rank one and is generated by $\beta_\epsilon$. No multiple is
an isomorphism since $N>1$ and $g_C>0$. A unimodular divisor would
induce just such an isomorphism.

\paragraph{Scope of the construction.}
The sharp bound $2d$ concerns how many distinct factors can be
needed to detect a failure on a product. It gives no bound on
the smallest dimension of a simple variety realizing a specified
group. The construction uses very general complex fibers, and
does not give descent to a number field.

\section*{AI use declaration}
OpenAI's ChatGPT assisted in developing and checking mathematical
arguments, comparing the literature, and drafting and revising the text.

\clearpage
\renewcommand{\bibfont}{\normalsize}
\setlength{\bibsep}{6pt}

\end{document}